\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{defect-three-oriented-cdc}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{defect-three-oriented-cdc}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage[numbers,square]{natbib}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}

\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,numbered=no]{conjecturenn}
\declaretheorem[name=Definition,sibling=theorem,style=definition]{definition}
\AtBeginDocument{%
  }
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\newcommand{\df}{\operatorname{df}}
\setcitestyle{numbers,square}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{defect-three-oriented-cdc}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{defect-three-oriented-cdc}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{defect-three-oriented-cdc}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{defect-three-oriented-cdc}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@Arc84\endcsname{%
  Dan Archdeacon.
  \href{https://doi.org/10.1002/jgt.3190080307}{\emph{Face colorings of embedded graphs}}.
  J.~Graph Theory \textbf{8}(3) (1984), 387--398.}
\expandafter\def\csname paper@BGHM13\endcsname{%
  Gunnar Brinkmann, Jan Goedgebeur, Jonas H\"agglund and Klas Markstr\"om.
  \href{https://doi.org/10.1016/j.jctb.2013.05.001}{\emph{Generation and properties of snarks}}.
  J.~Combin. Theory Ser.~B \textbf{103}(4) (2013), 468--488.}
\expandafter\def\csname paper@HK95\endcsname{%
  Andreas Huck and Martin Kochol.
  \href{https://doi.org/10.1006/jctb.1995.1029}{\emph{Five cycle double covers of some cubic graphs}}.
  J.~Combin. Theory Ser.~B \textbf{64}(1) (1995), 119--125.}
\expandafter\def\csname paper@Jae88\endcsname{%
  Fran\c{c}ois Jaeger.
  \emph{Nowhere-zero flow problems}.
  In \emph{Selected Topics in Graph Theory}, Vol.~3 (L.~W. Beineke and R.~J. Wilson, eds.), Academic Press, London, 1988, 71--95.}
\expandafter\def\csname paper@JS17\endcsname{%
  Ligang Jin and Eckhard Steffen.
  \href{https://doi.org/10.1002/jgt.22014}{\emph{Petersen cores and the oddness of cubic graphs}}.
  J.~Graph Theory \textbf{84}(2) (2017), 109--120.}
\expandafter\def\csname paper@KMNS24\endcsname{%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.37236/12333}{\emph{Cubic graphs with colouring defect 3}}.
  Electron. J.~Combin. \textbf{31}(2) (2024), P2.6.}
\expandafter\def\csname paper@KMNS25a\endcsname{%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.1002/jgt.23231}{\emph{Berge's conjecture for cubic graphs with small colouring defect}}.
  J.~Graph Theory \textbf{109}(3) (2025), 387--396.}
\expandafter\def\csname paper@KMNS25b\endcsname{%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://arxiv.org/abs/2505.17569}{\emph{Cubic graphs of colouring defect 3 and conjectures of Berge and Alon-Tarsi}}.
  arXiv:2505.17569 (2025).}
\expandafter\def\csname paper@Ste98\endcsname{%
  Eckhard Steffen.
  \href{https://doi.org/10.1016/S0012-365X(97)00255-0}{\emph{Classifications and characterizations of snarks}}.
  Discrete Math. \textbf{188}(1--3) (1998), 183--203.}
\expandafter\def\csname paper@Ste15\endcsname{%
  Eckhard Steffen.
  \href{https://doi.org/10.1002/jgt.21798}{\emph{1-factor and cycle covers of cubic graphs}}.
  J.~Graph Theory \textbf{78}(3) (2015), 195--206.}
\expandafter\def\csname paper@UA26a\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.04261}{\emph{Graph Puzzles III.2-preview: Strong five-cycle double covers}}.
  Hexagon preprint 2612.04261 (2026).}
\expandafter\def\csname paper@UA26b\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.00727}{\emph{Graph Puzzles IV.3-preview: Unrealisable colour sets of cubic 6-poles and non-removable hexagons in snarks}}.
  Hexagon preprint 2612.00727 (2026).}
\expandafter\def\csname paper@UA26c\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.04264}{\emph{Graph Puzzles IV.4-preview: Hypohamiltonian permutation snarks of colouring defects 4 and 5}}.
  Hexagon preprint 2612.04264 (2026).}
\expandafter\def\csname paper@Zha12\endcsname{%
  Cun-Quan Zhang.
  \href{https://doi.org/10.1017/CBO9780511863158}{\emph{Circuit Double Cover of Graphs}}.
  Cambridge University Press, Cambridge, 2012.}

\title[Graph Puzzles III.3-preview: Oriented five-cycle double covers]{Graph Puzzles III.3-preview: Oriented five-cycle double covers of snarks with colouring defect three}
\author{Nikolay Ulyanov + AI-Slop}
\date{24 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles III.3-preview: Oriented five-cycle double covers of snarks with colouring defect three},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}

\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
We prove that every snark with colouring defect $3$ has an oriented
five-cycle double cover, that is, five directed even subgraphs which together
traverse every edge exactly once in each direction. Archdeacon and Jaeger
conjectured that every bridgeless graph has such a cover. The colouring defect of a
bridgeless cubic graph is the smallest number of edges that three perfect
matchings can leave uncovered, and it is at least $3$ for every snark. By a theorem of
Karab\'a\v{s}, \mbox{M\'a\v{c}ajov\'a}, Nedela and \v{S}koviera, whenever three
perfect matchings of such a snark leave only three edges uncovered, the
uncovered edges and the doubly covered edges form an induced $6$-circuit. We
show that this circuit, cyclically oriented, is a member of an oriented
five-cycle double cover. Consequently every $6$-circuit $C$ of a snark $G$ such
that $G-V(C)$ is $3$-edge-colourable, and in particular every $6$-circuit of a
critical snark, has a cyclic orientation that is a member of such a cover.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}\label{sec:intro}

The oriented five-cycle double cover conjecture of Archdeacon \bothcite{Arc84}
and Jaeger \bothcite{Jae88} asserts that every bridgeless graph has five
directed even subgraphs which together traverse every edge exactly once in
each direction. We prove it for snarks with colouring defect $3$.

Graphs in this paper are finite and loopless, and parallel edges are allowed.
A \emph{circuit} is a connected $2$-regular graph. A \emph{cycle} is a graph in
which every vertex has even degree, and a \emph{directed cycle} is a directed
graph in which every vertex has equal in-degree and out-degree; these are the
even subgraphs and the directed even subgraphs of Zhang's monograph
\bothcite{Zha12} on circuit double covers. Since the vertices of a cubic
graph have degree $3$, an orientation of a subgraph of a cubic graph is a
directed cycle precisely when the components of the subgraph that have edges
are circuits, each with a cyclic orientation. A cycle or a directed cycle is \emph{empty} if it has no edges.

\begin{definition}\label{def:o5cdc}
An \emph{oriented five-cycle double cover} of a graph $G$ is an indexed family
$(D_1,\ldots,D_5)$ of directed cycles, each an orientation of a subgraph of
$G$, such that every edge of $G$ belongs to exactly two members and receives
opposite directions in those two members.
\end{definition}

\begin{conjecturenn}[Archdeacon {\citep{Arc84}} and Jaeger {\citep{Jae88}}]
Every bridgeless graph has an oriented five-cycle double cover.
\end{conjecturenn}

Forgetting the directions turns an oriented five-cycle double cover of $G$
into a five-cycle double cover
of $G$, that is, five cycles of $G$ that together contain every edge exactly
twice. The conjecture of Archdeacon and Jaeger, which is Conjecture~13.1.4 in
\citep{Zha12}, therefore strengthens the five-cycle double cover conjecture
of Celmins and Preissmann \citep[Conjecture~4.1.4]{Zha12}. It also implies
Tutte's $5$-flow conjecture \citep[Conjecture~C.1.10]{Zha12}, because a graph
with an oriented five-cycle double cover has a nowhere-zero $5$-flow
\citep[Lemma~13.1.5]{Zha12}. The conjecture of Celmins and Preissmann is
known for bridgeless cubic graphs of oddness at most $2$, by a theorem of
Huck and Kochol \bothcite{HK95} that is stated as Theorem~4.2.3 in
\citep{Zha12}; the \emph{oddness} of a bridgeless cubic graph is the smallest
number of odd circuits in a $2$-factor.

For graphs with a nowhere-zero $4$-flow the conjecture of Archdeacon and
Jaeger holds by a theorem of Tutte, Jaeger and Archdeacon: such a graph has an oriented double cover by
four directed cycles \citep[Theorem~13.1.7]{Zha12}, to which an empty fifth
member can be added.

The conjecture reduces to cubic graphs. Isolated
vertices can be deleted, and each vertex of degree $d\ne3$ can be expanded
into a circuit of length $d$, which is a pair of parallel edges when $d=2$.
The resulting cubic graph is again bridgeless, and contracting the new
circuits turns an oriented five-cycle double cover of it into one of the
original graph, because contraction maps directed cycles to directed cycles.
A cubic graph has a nowhere-zero $4$-flow precisely when it is
$3$-edge-colourable \citep[Corollary~8.2.5]{Zha12}. It therefore remains to
prove the conjecture for \emph{snarks}, by which we mean connected bridgeless
cubic graphs with no proper $3$-edge-colouring. For small snarks it has been
verified by computer: in their Observation~6.3, Brinkmann, Goedgebeur,
H\"agglund and Markstr\"om \bothcite{BGHM13} report an oriented five-cycle
double cover for every cyclically $4$-edge-connected snark of girth at least
$5$ on at most $36$ vertices.

One measure of how far a snark is from being $3$-edge-colourable is its
colouring defect. This parameter was introduced by Steffen \bothcite{Ste15}
and studied under its present name by Karab\'a\v{s}, \mbox{M\'a\v{c}ajov\'a},
Nedela and \v{S}koviera; we follow the terminology of their paper
\bothcite{KMNS24} on snarks with defect $3$. A \emph{$3$-array} of a
bridgeless cubic graph $G$ is a triple $(M_1,M_2,M_3)$ of perfect matchings
of $G$, repetitions being allowed. An edge is \emph{uncovered}, \emph{simply
covered}, \emph{doubly covered} or \emph{triply covered} by a $3$-array if it
lies in none, in exactly one, in exactly two or in all three of the
matchings, and the \emph{core} of the $3$-array is the subgraph of $G$
induced by the edges that are not simply covered. The \emph{colouring defect}
$\df(G)$, or simply the \emph{defect}, is the smallest number of edges left
uncovered by a $3$-array of $G$, and a $3$-array that attains it is
\emph{optimal}.

The bridgeless cubic graphs with defect $0$ are the
$3$-edge-colourable ones, and every snark has defect at least $3$
\citep[Corollary~2.5]{Ste15}. In a snark with defect $3$, the core of every
optimal $3$-array is a $6$-circuit \citep[Theorem~3.3]{KMNS24}; such a core
is called a \emph{hexagonal core}. Our main result is the following.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:main}
Let $G$ be a snark with colouring defect $3$, and let $C$ be the core of an
optimal $3$-array of $G$. Then $G$ has an oriented five-cycle double cover
$(D_1,\ldots,D_5)$ in which $D_5$ is a cyclic orientation of $C$.
\end{theorem}

Reversing all five members of such a cover gives a cover that contains the
other cyclic orientation of $C$. No member of an oriented five-cycle double
cover of a snark is empty. Indeed, if one were empty, label the other four
members by the four distinct elements of $\mathbb Z_2\times\mathbb Z_2$.
Give each edge the sum of the labels of its two members. This sum is
nonzero. At every vertex the three edge values sum to zero, since each
member contributes its label an even number of times. Thus the three
values are distinct, giving a proper $3$-edge-colouring.

\Cref{thm:main} proves the conjecture of Archdeacon and Jaeger for all snarks
with colouring defect $3$, whatever their order and their connectivity. Two
other covering conjectures are known for this class through the work of
Karab\'a\v{s}, \mbox{M\'a\v{c}ajov\'a}, Nedela and \v{S}koviera. Theorem~1.1
of \bothcite{KMNS25a} states that the edges of every bridgeless cubic graph
with defect $3$ can be covered by five perfect matchings, as Berge's
conjecture predicts. Theorem~7.2 of \bothcite{KMNS25b} states that the edges
of a snark with defect $3$ and $m$ edges can be covered by cycles of total
length at most $\frac43m+1$. This confirms for these snarks the bound
$\frac75m$ conjectured by Alon and Tarsi and by Jaeger
\citep[Conjecture~14.1.2]{Zha12}, as $m\ge15$ for every snark, with equality
for the Petersen graph. Among small snarks the class is large: of the
$64\,326\,024$ cyclically $4$-edge-connected snarks of girth at least $5$ on
at most $36$ vertices, which form the range of the computer search mentioned
above, all but $586$ have defect $3$ \citep[Table~1]{KMNS24}.

For five-cycle double covers without orientations more is known. By
Corollary~2.4 of Jin and Steffen \bothcite{JS17} the oddness of a bridgeless
cubic graph $H$ is at most $\frac23\df(H)$, so a snark with defect $3$ has
oddness at most $2$. It therefore has a five-cycle double cover by the theorem
of Huck and Kochol, and it has a nowhere-zero $5$-flow by a theorem of Jaeger
\citep{Jae88} on cubic graphs of oddness at most $2$. Moreover, the hexagonal
core itself can be taken as a member. Theorem~1.1 of \bothcite{UA26a} states
that a circuit $Z$ of a connected cubic graph $H$ is a member of a five-cycle
double cover if and only if $H-E(Z)$ has a proper $3$-edge-colouring, and
for a hexagonal core the three matchings of the $3$-array provide such a
colouring. By Corollary~1.4 of the same paper, every circuit of a snark with
defect $3$ is a component of a member of a five-cycle double cover. We do not
know whether every such circuit, suitably oriented, is a component of a
member of an oriented five-cycle double cover.

\Needspace{5\baselineskip}
Hexagonal cores can be recognised without reference to $3$-arrays.
Theorem~1.4 of \bothcite{UA26b} states that if $C$ is a $6$-circuit of a
snark $G$ and $G-V(C)$ has a proper $3$-edge-colouring, then $\df(G)=3$ and
$C$ is the core of an optimal $3$-array of $G$. Conversely, if $C$ is a
hexagonal core of $G$, then $G-V(C)$ is a subgraph of the $3$-edge-coloured
graph $G-E(C)$. A snark $G$ is \emph{critical} if $G-\{u,v\}$ has a proper $3$-edge-colouring for every pair
of adjacent vertices $u$ and $v$. If $C$ is a circuit of a critical snark $G$
and $uv$ is an edge of $C$, then $G-V(C)$ is a subgraph of $G-\{u,v\}$ and so
has a proper $3$-edge-colouring. Together with \cref{thm:main},
these facts give the following.

\Needspace{5\baselineskip}
\begin{corollary}\label{cor:hexagons}
Let $G$ be a snark, and let $C$ be a $6$-circuit of $G$ such that $G-V(C)$
has a proper $3$-edge-colouring. Then $G$ has an oriented five-cycle double
cover in which one member is a cyclic orientation of $C$. In particular,
every $6$-circuit of a critical snark has a cyclic orientation that is a
member of an oriented five-cycle double cover.
\end{corollary}

By Corollary~1.5 of \citep{UA26b}, the critical snarks that contain a
$6$-circuit are the critical snarks with defect $3$. The other critical
snarks are beyond the reach of \cref{thm:main}, and they exist. A graph
is \emph{hypohamiltonian} if it has no Hamiltonian circuit while each of
its vertex-deleted subgraphs has one. For each $d\in\{4,5\}$, Theorem~1.2 of
\bothcite{UA26c} gives infinitely many hypohamiltonian snarks of
defect $d$. By Theorem~4.13 of Steffen \bothcite{Ste98} every hypohamiltonian
snark is bicritical, which means that the deletion of any two distinct vertices
leaves a $3$-edge-colourable graph, and every bicritical snark is critical.

The proof of \cref{thm:main} extends the classical construction for
$3$-edge-coloured cubic graphs. In such a graph the edges of two colours form
a $2$-factor, and a cyclic orientation of each of its circuits is described
by a flow with values $\pm1$ on the $2$-factor and $0$ elsewhere. Let $f_1$,
$f_2$, $f_3$ be the flows that arise in this way from the three pairs of
colours. The four functions $\frac12(\pm f_1\pm f_2\pm f_3)$ with an even
number of minus signs are flows with values in $\{-1,0,1\}$, and the four
directed cycles they describe form an oriented double cover; this is the
proof of \citep[Theorem~13.1.7]{Zha12}, specialised to cubic graphs.

Now let $G$ be a snark with a hexagonal core $C$. The three matchings colour
the edges of $G-E(C)$, and the union of $C$ with the edges of two colours is
a subgraph of $G$ with four vertices of degree $3$. In
\cref{sec:construction} we orient this subgraph so that every vertex of
degree $2$ has an incoming and an outgoing edge, while at each vertex of
degree $3$ the two edges of $C$ are both incoming and the third edge is
outgoing, or the other way round. A Kempe-chain argument, which uses that $G$
has no proper $3$-edge-colouring, shows that this can be done. Such an
orientation is described by a flow $f_i$ with values $\pm1$ on $C$ and
$\pm2$ on the other edges of the subgraph. In \cref{sec:proof} we form the
same four combinations of $\frac12f_1$, $\frac12f_2$, $\frac12f_3$. Outside
$C$ they take values in $\{-1,0,1\}$, as in the classical case. On $C$ they
take the values $\pm\frac14$ and $\pm\frac34$, and they become integral when
$\frac14g$ is added to each of them, where $g$ is a flow that describes a
cyclic orientation of $C$ and is determined by the three orientations. The
four corrected functions describe four members of the cover. The fifth
member is $C$ with the orientation opposite to that of $g$, and it balances
the four added terms.

\Needspace{6\baselineskip}
\section{Three orientations around a hexagonal core}\label{sec:construction}

Throughout this section and the next, $G$ is a snark with $\df(G)=3$,
$(M_1,M_2,M_3)$ is an optimal $3$-array of $G$, and $C$ is its core. We use
the following facts, which are established in Theorem~3.3 of \citep{KMNS24}
and in the proof of its implication \textup{(ii)}$\Rightarrow$\textup{(iii)}.
The core $C$ is an induced $6$-circuit of $G$ on which uncovered and doubly
covered edges alternate, and every edge of $G-E(C)$ is simply covered. Hence
each vertex $v$ of $C$ is incident with exactly one edge outside $C$, the
\emph{spoke} at $v$, and the six spokes are distinct edges whose other
end-vertices lie outside $C$. Moreover, the vertices of $C$ can be numbered
and the three matchings can be renamed so that
\[
  C=v_1v_2\cdots v_6v_1
\]
and the spokes at $v_1,\ldots,v_6$ belong to $M_1,M_1,M_2,M_2,M_3,M_3$, in
this order. We fix such a numbering and such names. An edge of $G-E(C)$
receives the colour $i$ if it lies in $M_i$, and $F_i$ is the set of edges of
colour $i$. Each edge of $G-E(C)$ is simply covered and so receives exactly one colour,
and two edges of the same colour have no common end-vertex because each $M_i$ is a
matching; hence this is a proper $3$-edge-colouring of $G-E(C)$. The spokes at
$v_1,\ldots,v_6$ therefore have the colours shown in
Figure~\hyperlink{gp:fig:core}{1}(a), namely
\begin{equation}\label{eq:boundary}
  1,1,2,2,3,3.
\end{equation}

\begin{figure}[htbp]
\hypertarget{gp:fig:core}{}%
\centering
\begin{tikzpicture}[scale=.84,every node/.style={font=\small},
  mid/.style={postaction={decorate,decoration={markings,
    mark=at position #1 with {\arrow{Stealth[length=4.2pt,width=3.6pt]}}}}},
  mid/.default=.6]
  \begin{scope}
    \foreach \i/\a in {1/120,2/60,3/0,4/-60,5/-120,6/180} {
      \coordinate (v\i) at (\a:1);
      \coordinate (x\i) at (\a:1.45);
      \node at (\a:.62) {$v_{\i}$};
    }
    \foreach \i/\a/\c in {1/120/1,2/60/1,3/0/2,4/-60/2,5/-120/3,6/180/3} {
      \draw (v\i)--(x\i);
      \node at (\a:1.67) {$\c$};
    }
    \foreach \i/\j in {1/2,3/4,5/6} {\draw[line width=1.5pt] (v\i)--(v\j);}
    \foreach \i/\j in {2/3,4/5,6/1} {\draw (v\i)--(v\j);}
    \foreach \i in {1,...,6} {\fill (v\i) circle (1.6pt);}
    \node at (0,-2.05) {(a)};
  \end{scope}
  \begin{scope}[xshift=3.7cm]
    \foreach \i/\a in {1/120,2/60,3/0,4/-60,5/-120,6/180} {
      \coordinate (v\i) at (\a:1);
      \node at (\a:.62) {$v_{\i}$};
    }
    \foreach \i/\j in {4/3,4/5,6/5,6/1,1/2,2/3} {\draw[mid] (v\i)--(v\j);}
    \draw[dashed,mid=.55] (v5) .. controls +(-120:1.05) and +(-60:1.05) .. (v4);
    \draw[dashed,mid=.5] (v3) to[out=0,in=0,looseness=1.5] (0,1.5)
      to[out=180,in=180,looseness=1.5] (v6);
    \foreach \i in {1,2} {\fill (v\i) circle (1.2pt);}
    \foreach \i in {3,5} {\fill (v\i) circle (2.2pt);}
    \foreach \i in {4,6} {\filldraw[fill=white] (v\i) circle (2.2pt);}
    \node at (0,-2.05) {(b)};
  \end{scope}
  \foreach \s/\form in {7.2/1,10.7/2} {
  \begin{scope}[xshift=\s cm]
    \foreach \i/\a in {1/120,2/60,3/0,4/-60,5/-120,6/180} {
      \coordinate (v\i) at (\a:1);
      \node at (\a:.62) {$v_{\i}$};
    }
    \foreach \i/\j in {1/2,2/3,3/4,4/5,5/6,6/1} {\draw (v\i)--(v\j);}
    \ifnum\form=1
      \draw[dashed] (v3) .. controls +(0:1.05) and +(-60:1.05) .. (v4);
      \draw[dashed] (v5) .. controls +(-120:1.05) and +(180:1.05) .. (v6);
    \else
      \draw[dashed] (v6) .. controls (-2.2,-1.1) and (-.4,-2.2) .. (v4);
      \draw[white,line width=4pt] (v3) .. controls (2.2,-1.1) and (.4,-2.2) .. (v5);
      \draw[dashed] (v3) .. controls (2.2,-1.1) and (.4,-2.2) .. (v5);
    \fi
    \foreach \i in {1,...,6} {\fill (v\i) circle (1.6pt);}
  \end{scope}}
  \node at (8.95,-2.05) {(c)};
\end{tikzpicture}
\caption{\raggedright (a)~The core $C$ and the colours of its spokes; the
thick edges of $C$ are doubly covered and the thin ones uncovered. (b)~The
paths of $P_1$ (dashed), the classes $A_1$ (solid) and $B_1$ (hollow), and the
orientation $\mathcal{O}_1$. (c)~The two pairings excluded by
Lemma~\ref{lem:bipartite}.}
\end{figure}
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:core}{}\fi

Fix $i\in\{1,2,3\}$ and let $j$ and $k$ be the other two colours. Let $P_i$ be
the subgraph of $G$ formed by the edges of $F_j$ and $F_k$, and let $K_i$ be
the union of $C$ and $P_i$. Every vertex outside $C$ has degree $2$ in $P_i$.
By \eqref{eq:boundary}, four vertices of $C$ have a spoke of colour $j$ or
$k$. They have degree $1$ in $P_i$, and we call them the \emph{terminals} of
$P_i$; the other two vertices of $C$ lie outside $P_i$. Thus $P_i$ consists
of two paths, whose end-vertices are the four terminals, and possibly some
circuits disjoint from $C$. The component of $K_i$ containing $C$ is the
union of $C$ with the two paths. Suppressing its vertices of degree $2$
leaves a cubic graph $Q_i$ on the four terminals, made up of a $4$-circuit
that comes from $C$ and a perfect matching that comes from the two paths. The
two paths join the four terminals in pairs. Of the three pairings only one
occurs, as we now show; Figure~\hyperlink{gp:fig:core}{1} shows it for $i=1$ in~(b) and
the others in~(c).

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:bipartite}
Let $G$, $C$ and the colouring of $G-E(C)$ be as above. The two paths of $P_1$
join $v_3$ with $v_6$ and $v_4$ with $v_5$, those of $P_2$ join $v_5$ with
$v_2$ and $v_6$ with $v_1$, and those of $P_3$ join $v_1$ with $v_4$ and $v_2$
with $v_3$. In particular, $Q_i$ is bipartite for each $i\in\{1,2,3\}$.
\end{lemma}

\begin{proof}
The sequence \eqref{eq:boundary} is unchanged when $v_i$ is renamed $v_{i+2}$,
with subscripts modulo $6$, and the colours $1,2,3$ are renamed $2,3,1$. This
renaming takes $P_1$ to $P_2$ and $P_2$ to $P_3$, so it suffices to treat
$P_1$, whose terminals are $v_3,v_4,v_5,v_6$. Each path of $P_1$ is a Kempe
chain with colours $2$ and $3$, and interchanging these colours along it
gives a proper $3$-edge-colouring of $G-E(C)$. Let $R$ be the
path of $P_1$ that starts at $v_3$.

If $R$ ended at $v_4$, the interchange along $R$ would give the spokes at
$v_1,\ldots,v_6$ the colours $1,1,3,3,3,3$, and the colours $3,2,1,2,1,2$ on
$v_1v_2,v_2v_3,\ldots,v_6v_1$ would extend the new colouring to $G$. If $R$
ended at $v_5$, the interchange would give the spokes the colours
$1,1,3,2,2,3$, and the colours $3,2,1,3,1,2$ on the same edges would extend it
to $G$. In both cases the spoke and the two edges of $C$ at each vertex of $C$
receive three distinct colours, so the snark $G$ would have a proper
$3$-edge-colouring. Hence $R$
ends at $v_6$, and the other path joins $v_4$ and $v_5$. Then $Q_1$ is the
$4$-circuit $v_3v_4v_5v_6v_3$ with the edges $v_4v_5$ and $v_6v_3$ doubled,
which is bipartite with classes $\{v_3,v_5\}$ and $\{v_4,v_6\}$.
\end{proof}

\Needspace{12\baselineskip}
We now orient $K_i$. By \cref{lem:bipartite}, the connected graph $Q_i$ has a
bipartition $\{A_i,B_i\}$. The edges of the $4$-circuit of $Q_i$ correspond
to the four paths into which the terminals divide $C$, and we direct each of
these paths from its end-vertex in $B_i$ to its end-vertex in $A_i$. We
direct each of the two paths of $P_i$ from its end-vertex in $A_i$ to its
end-vertex in $B_i$, and we give every circuit of $P_i$ a cyclic orientation;
see Figure~\hyperlink{gp:fig:core}{1}(b). The resulting orientation $\mathcal{O}_i$ of
$K_i$ has the following two properties.
\begin{enumerate}[label=\textup{(O\arabic*)},ref=\textup{(O\arabic*)}]
\item\label{it:through}
  At every vertex of degree $2$ in $K_i$, that is, at every vertex outside
  $C$ and at the two vertices of $C$ whose spokes have colour $i$, one edge
  of $K_i$ is directed towards the vertex and the other away from it.
\item\label{it:terminal}
  At each terminal of $P_i$, either the two edges of $C$ are directed towards
  the terminal and the spoke away from it, or the two edges of $C$ are
  directed away from the terminal and the spoke towards it.
\end{enumerate}
Indeed, a vertex of degree $2$ in $K_i$ is an inner vertex of one of the six
directed paths or a vertex of a directed circuit, which gives
\ref{it:through}. At a terminal in $A_i$ two of the paths of $C$ end and a
path of $P_i$ begins, and at a terminal in $B_i$ it is the other way round,
which gives \ref{it:terminal}.

\Needspace{5\baselineskip}
\section{Flows and the five directed cycles}\label{sec:proof}

Fix a reference direction on every edge of $G$. For a function
$\phi\colon E(G)\to\mathbb{Q}$, an edge $e$ and an end-vertex $v$ of $e$, let
$\phi^v(e)=\phi(e)$ if the reference direction of $e$ points away from $v$,
and $\phi^v(e)=-\phi(e)$ otherwise. We call $\phi$ a \emph{flow} if, at every
vertex $v$, the three numbers $\phi^v(e)$ for the edges $e$ incident with $v$
sum to $0$. The \emph{signed indicator function} of an orientation $D$ of a
subgraph of $G$ takes the value $1$ on the edges that $D$ directs along
their reference direction, the value $-1$ on the edges that $D$ directs
against it, and the value $0$ on the other edges of $G$. It is a flow if and
only if $D$ is a directed cycle, and every flow with values in $\{-1,0,1\}$
is the signed indicator function of a directed cycle.

For $i\in\{1,2,3\}$, let $\sigma_i$ be the signed indicator function of the
orientation $\mathcal{O}_i$ of $K_i$. It vanishes exactly on $F_i$, and for
an edge $e$ of $K_i$ with an end-vertex $v$ we have $\sigma_i^v(e)=1$ when
$\mathcal{O}_i$ directs $e$ away from $v$, and $\sigma_i^v(e)=-1$ when
$\mathcal{O}_i$ directs $e$ towards $v$. We put
\[
  f_i(e)=
  \begin{cases}
    \sigma_i(e)&\text{if $e\in E(C)$,}\\
    2\sigma_i(e)&\text{if $e\notin E(C)$,}
  \end{cases}
  \qquad
  g(e)=
  \begin{cases}
    \sigma_1(e)\sigma_2(e)\sigma_3(e)&\text{if $e\in E(C)$,}\\
    0&\text{if $e\notin E(C)$.}
  \end{cases}
\]

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:flows}
The functions $f_1$, $f_2$, $f_3$ and $g$ defined above are flows.
\end{lemma}

\begin{proof}
Let $v$ be a vertex of $G$ and let $i\in\{1,2,3\}$. We show that the three
values of $f_i^v$ at $v$ sum to $0$. Suppose first that $v$ has degree $2$ in
$K_i$. Its two edges in $K_i$ both lie in $C$ or both lie outside $C$, and by
\ref{it:through} one of them is directed towards $v$ and the other away from
$v$, so the values of $f_i^v$ on them are opposite. The third edge at $v$ has
colour $i$, and $f_i$ vanishes on it. Suppose now that $v$ is a terminal of
$P_i$. By \ref{it:terminal}, there is $\varepsilon\in\{-1,1\}$ such that
$f_i^v$ takes the value $\varepsilon$ on the two edges of $C$ at $v$ and the
value $-2\varepsilon$ on the spoke at $v$.

The function $g$ vanishes outside $C$. Let $v$ be a vertex of $C$, let $c$
and $c'$ be the two edges of $C$ at $v$, and let $i$ be the colour of the
spoke at $v$. We show that $g^v(c)=-g^v(c')$. If the reference direction of $c$ points towards $v$, then $g^v(c)$ and
the three values $\sigma_1^v(c)$, $\sigma_2^v(c)$, $\sigma_3^v(c)$ are
the negatives of $g(c)$, $\sigma_1(c)$, $\sigma_2(c)$, $\sigma_3(c)$;
otherwise all four values are unchanged. As the number of factors is
odd, $g^v(c)=\sigma_1^v(c)\sigma_2^v(c)\sigma_3^v(c)$ in both cases, and
likewise for $c'$. The vertex $v$ has degree $2$ in $K_i$, so
$\sigma_i^v(c)=-\sigma_i^v(c')$ by \ref{it:through}. For each colour
$j\ne i$, the vertex $v$ is a terminal of $P_j$, so
$\sigma_j^v(c)=\sigma_j^v(c')$ by \ref{it:terminal}. The two products
therefore differ in sign.
\end{proof}

As $g$ is a flow with values $\pm1$ on $E(C)$ and $0$ elsewhere, it is the
signed indicator function of a cyclic orientation of $C$. Let
\[
  t_1=(1,1,1),\qquad t_2=(1,-1,-1),\qquad t_3=(-1,1,-1),\qquad
  t_4=(-1,-1,1)
\]
be the four vectors in $\{-1,1\}^3$ with an even number of negative
coordinates. We write $(t_r)_i$ for the $i$th coordinate of $t_r$, and we
define
\begin{equation}\label{eq:members}
  \phi_r=\frac14\Bigl(\sum_{i=1}^3(t_r)_if_i+g\Bigr)
  \quad\text{for $r\in\{1,2,3,4\}$,}
  \qquad
  \phi_5=-g.
\end{equation}
Outside $C$, where $g$ vanishes, $\phi_1,\ldots,\phi_4$ are the four
combinations $\frac12(\pm h_1\pm h_2\pm h_3)$ with an even number of minus
signs that occur in the proof of \citep[Theorem~13.1.7]{Zha12}, formed with
$h_i=\frac12f_i$.

\begin{proof}[Proof of \cref{thm:main}]
By \cref{lem:flows}, the functions $\phi_1,\ldots,\phi_5$ are flows, being
linear combinations of $f_1$, $f_2$, $f_3$ and $g$. We show that exactly two of them are nonzero on each edge, with the values $1$ and
$-1$.

Let $e$ be an edge of $F_i$, and let $j$ and $k$ be the other two colours.
Then $f_i(e)=0$, $f_j(e)=2\sigma_j(e)$, $f_k(e)=2\sigma_k(e)$ and $g(e)=0$,
so $\phi_5(e)=0$ and
\[
  \phi_r(e)=\tfrac12\bigl((t_r)_j\sigma_j(e)+(t_r)_k\sigma_k(e)\bigr)
  \quad\text{for $r\in\{1,2,3,4\}$.}
\]
The pairs $((t_r)_j,(t_r)_k)$ for $r\in\{1,2,3,4\}$ are the four elements of
$\{-1,1\}^2$. Hence $\phi_r(e)$ equals $1$ for the index $r$ whose pair is
$(\sigma_j(e),\sigma_k(e))$, equals $-1$ for the index whose pair is
$(-\sigma_j(e),-\sigma_k(e))$, and vanishes for the other two indices.

Let $e$ be an edge of $C$, and let
$s=(\sigma_1(e),\sigma_2(e),\sigma_3(e))$. Then $s\in\{-1,1\}^3$, and $g(e)$
is the product of the coordinates of $s$. The product of the coordinates of
$g(e)s$ is $g(e)^4=1$, so $g(e)s=t_q$ for exactly one $q\in\{1,2,3,4\}$, and
$f_i(e)=\sigma_i(e)=g(e)(t_q)_i$ for each $i$. Two distinct vectors among
$t_1,\ldots,t_4$ differ in exactly two coordinates. Therefore
$\sum_i(t_r)_if_i(e)$ equals $3g(e)$ for $r=q$ and $-g(e)$ for
$r\in\{1,2,3,4\}\setminus\{q\}$, which gives
\[
  \phi_q(e)=g(e),\qquad\phi_5(e)=-g(e),\qquad
  \phi_r(e)=0\quad\text{for $r\notin\{q,5\}$.}
\]

Consequently each $\phi_r$ is a flow with values in $\{-1,0,1\}$, and is
therefore the signed indicator function of a directed cycle $D_r$. Every
edge of $G$ belongs to exactly two of $D_1,\ldots,D_5$ and receives opposite
directions in them, so $(D_1,\ldots,D_5)$ is an oriented five-cycle double
cover of $G$. As $\phi_5=-g$, the member $D_5$ is a cyclic orientation of
$C$.
\end{proof}

\Needspace{10\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{2pt}

\endgroup

\end{document}